\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdfauthor={Kaiwen Jin},pdftitle={Uniqueness of Glimm--Lax solutions for bounded measurable data}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{Uniqueness of Glimm--Lax solutions for bounded measurable data}
\author{Kaiwen Jin\thanks{\texttt{yui.ui.siki@gmail.com}}}
\date{December 25, 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove uniqueness in the Glimm--Lax class for one-dimensional, strictly hyperbolic \(2\times2\) systems of conservation laws with \(C^4\) flux and two genuinely nonlinear fields.
The initial data may be arbitrary measurable functions sufficiently close in \(L^\infty\) to a constant state.
In particular, no positive fractional Sobolev regularity is required.
The proof compares spatial primitives of two solutions.
Their difference is \(O(t)\) near the initial time, even when the states approach the common trace without a prescribed rate.
By controlling sums of increments on disjoint intervals we obtain a comparison from \(t\) to \(Qt\) at a cost of order \(\sqrt Q\), for any fixed large \(Q\) and sufficiently small amplitude depending on \(Q\).
\end{abstract}

\section{Introduction}

For a system of conservation laws on the line,
\[
 u_t+f(u)_x=0,\qquad u(0,x)=u_0(x),\qquad u(t,x)\in\mathbb R^2,
\]
small amplitude allows oscillations of order one in total variation on arbitrarily short intervals.
Glimm and Lax \cite{GL} constructed global solutions for small bounded data in the genuinely nonlinear case.
Bianchini, Colombo and Monti \cite{BCM} gave a front tracking construction that relaxes geometric restrictions on the wave curves. A striking feature of these solutions is that at every positive time they have locally bounded variation.
Does this regularization suffice to determine the whole wave field from its initial trace?

The difficulty lies at the initial time.
For solutions of small total variation, Bressan and Guerra \cite{BG} proved uniqueness in the semigroup domain in the presence of a strictly convex entropy.
The Glimm--Lax estimate on a fixed interval allows the variation to grow like \(1/t\) as \(t\downarrow0\).
Bressan, Marconi and Vaidya \cite{BMV} obtained uniqueness results under faster decay and studied stability by following shifts of waves. A comparison begun at a positive time can lose a power of that starting time.
An algebraic rate of convergence to the trace can compensate for such a loss.

Cheng, Faile and Krupa \cite[Theorem~1.1 and Corollary~1.1]{CFK} proved uniqueness in the Glimm--Lax class for small data in \(W^{s,p}_{\rm loc}\) with \(s>0\) and \(1\le p\le\infty\).
Their argument obtains a power rate at the initial time.
They ask in \cite[Section~1.6, Open Problem~1]{CFK} whether uniqueness persists for data outside every fractional Sobolev space.
Mere convergence in local \(L^1\) supplies no such rate.
Approximating the datum by smooth functions still leaves the problem of comparing an arbitrary solution with those approximations near time zero.

We prove uniqueness for every sufficiently small bounded measurable datum.
Here is the precise class we use.
Let \(d\in\mathbb R^2\), \(R>0\), and \(f\in C^4(B_R(d);\mathbb R^2)\).
Assume that \(Df\) has two distinct real eigenvalues at each state and that the derivative of each eigenvalue along its eigenvector is nonzero.
Fix the Glimm--Lax constant \(C_0>0\) for \(f,d\).
Given a measurable \(u_0\colon\mathbb R\to B_R(d)\), set
\(a=\|u_0-d\|_{L^\infty(\mathbb R)}\).
A Glimm--Lax solution here is a bounded distributional solution on \((0,\infty)\times\mathbb R\) with strong initial trace \(u_0\) in \(L^1_{\rm loc}(\mathbb R)\) satisfying all convex entropy inequalities
\[
 \partial_t\eta(u)+\partial_x q(u)\le0,\qquad Dq=D\eta\,Df,
\]
and, for \(t,L>0\),
\[
 \|u(t)-d\|_\infty\le C_0\sqrt a,\qquad
 \sup_{b\in\mathbb R}\operatorname{TV}\big(u(t);[b,b+L]\big)
     \le C_0\left(\sqrt a+\frac{L}{t}\right).
\]
Entropy inequalities are understood in distributions against nonnegative test functions.
As usual in this local problem, they include pairs defined on a state neighborhood containing the essential range, see \cite[Sections~1.1 and 3]{CFK}. The proof uses just one uniformly convex \(C^2\) entropy there.

\begin{theorem}\label{thm:main}
Under these assumptions there exists \(\delta>0\), independent of the datum, such that for every Lebesgue measurable \(u_0\colon\mathbb R\to B_R(d)\) with \(a\le\delta\), there is at most one Glimm--Lax solution with initial value \(u_0\), up to equality almost everywhere.
\end{theorem}

In particular the threshold is independent of any regularity exponent, and the theorem covers the data in Open Problem~1 of \cite{CFK} with the same solution bounds.
Neither solution has to arise from a prescribed approximation.
Of the questions concerning uniqueness and continuous dependence discussed in \cite[Section~8]{Br}, we address uniqueness.

\paragraph{Idea of the proof.}
The equation provides a rate for a different quantity. A primitive \(U\) satisfying \(U_x=u\), \(U_t=-f(u)\) is Lipschitz in time.
If two solutions start with the same datum, their primitives can be normalized to agree initially.
Their difference is then \(O(t)\) uniformly on the line.
We need a comparison from \(t\) to \(Qt\) whose cost grows more slowly than \(Q\). A maximum estimate for the primitives alone gives poor control of this cost.

We also measure how much a primitive changes on a list of \(n\) intervals with disjoint interiors.
For each component we sum the absolute increments and divide by \(\sqrt n\). We take the supremum over all lists and all \(n\), then the maximum of this quantity and the supremum norm, and finally the maximum over components.
This normalization has a simple consequence.
Joining \(m\) spatial intervals costs at most a constant times \(\sqrt m\).
We will show that for any fixed time ratio, after reducing the amplitude, the comparison on a single region of dependence costs at most an absolute constant in this norm.
For a terminal interval of length \(Qt\), the region at time \(t\) has length \(O(Qt)\).
Joining its pieces of length \(t\) therefore costs only \(O(\sqrt Q)\), as required.

Two estimates enter that comparison.
The first controls small excursions of the primitive by a maximum principle with a time-dependent constant.
For the second, we follow the ordered endpoints of the intervals along characteristics of the averaged flux Jacobian.
The resulting signed transport has a small error because a change of the space coordinate cancels the mixed quadratic term of the flux at the reference state.
The narrow regions reached by waves of one family, also important in \cite[Lemma~3.2]{BMV}, allow us to sum the errors.
Interpolating the primitive between its large excursions then makes both estimates effective at once.

Section~\ref{sec:coord} gives the change of variables.
Section~\ref{sec:fronts} constructs the approximations and identifies their limits locally.
Sections~\ref{sec:max} and \ref{sec:transport} prove the two estimates, which we combine in Section~\ref{sec:increments}. The appendix collects the analytic facts used for representatives and traces.

We use Lebesgue measure and essential suprema for states.
Variation uses Euclidean distance and one-sided representatives as in Appendix~\ref{app:variation}. The estimate on open intervals suffices.
We use the continuous \(L^1_{\rm loc}\) versions at positive times, which exist by Appendix~\ref{app:traces}. The letter \(C\) denotes a positive constant that may increase and depends on the flux and the fixed bounds and coordinate neighborhoods.
We indicate additional dependencies by subscripts or in the text.
Estimates in Euclidean norm, maximum norm or the sum of the two absolute components differ by factors at most two.
For the iteration we take maxima over the components explicitly.

\section{A change of space coordinate}\label{sec:coord}
\subsection{Potentials with a common initial value}
We shall compare primitives of the two solutions.
To see what must be normalized, first subtract the center and flux there and choose the eigenvectors at the center as linear state basis, changing the flux by the same linear transformation on its values and the inverse on its argument.
Convexity and the compatibility of entropy pairs are preserved by composition.
Bounds change by fixed factors.
Thus \(d=f(0)=0\),
\(Df(0)=\operatorname{diag}(\ell_1,\ell_2)\) with \(\ell_1<\ell_2\), and we choose the signs so \(\partial_{ii} f_i(0)>0\).
Indeed differentiating the eigenvalue equation in direction \(e_i\) gives precisely this derivative for \(D_i\lambda_i(0)\).
The two eigenvalues are \(C^3\) on a smaller ball by the quadratic formula and the eigenvectors with component \(i\) equal to one are \(C^3\) by the other row of the eigenvalue equation.
When \(a=0\) the asserted bound forces the constant solution.
In what follows \(r=\sqrt a>0\) is small and \(R\) continues to denote the original radius.

A primitive anchored at \(-\infty\) need not exist.
For each of the two solutions let
\[
 U(t,x)=\int_0^x u_0(z)\,dz-\int_0^t f(u(s,x))\,ds .
\]
Then \(U_t=-f(u), U_x=u\) in distributions.
In fact for a smooth compactly supported \(\varphi(x)\), the function \(\int u(t,x)\varphi(x)\,dx\) has distributional derivative \(\int f(u(t,x))\varphi'(x)\,dx\).
Its integration constant is fixed by the strong trace.
This gives \(-\int U(t,x)\varphi'(x)\,dx=\int u(t,x)\varphi(x)\,dx\) for almost every \(t\).
Thus \(U\) has a Lipschitz representative with these bounds, by smoothing on rectangles and passing on a dense set of a.e. convergence using the uniform Lipschitz constants.
The representative takes the indicated initial values by the uniform time bound.
Slice derivatives and increments at positive times agree spatially with the continuous \(L^1_{\rm loc}\) version of \(u\), by Appendix~\ref{app:traces} and integration.

\subsection{Cancellation of the mixed derivative}
We want the mixed quadratic term in the flux to vanish at the center.
This makes the effect of a wave on the transverse eigenvector small in the difference equation of Section~\ref{sec:transport}. For this purpose choose a row \(c\) by
\[
 c_j=-\frac{\partial_{ij}f_i(0)}{\ell_i-\ell_j},\qquad \{i,j\}=\{1,2\}.
\]
Set
\[
 y=x+cU(t,x),\quad \rho=1+cu,\quad
 p=u/\rho,\quad F(p)=f(u)-p\,c f(u),\qquad u=p/(1-cp).
\]
We have \(1/2\le\rho\le2\) throughout the small states.
The map is bi-Lipschitz on each time slice by the spatial increment identity and onto the line.
Its inverse \(x(t,y)\) is also Lipschitz in time by the lower spatial slope.
Put \(V(t,y)=U(t,x(t,y))\).
Then
\[
 V_y=p,\qquad V_t=-F(p)
\]
where \(p\) is evaluated at the inverse point.
To justify these identities, smooth \(U\) on an enlarged rectangle.
Its derivatives converge locally in \(L^1\) with uniform bounds by Appendix~\ref{app:smooth} and the smoothed densities remain bounded below.
The smooth inverses converge uniformly on the smaller compact sets by the lower slope.
The derivative formulas for the smooth composition are \(U_x/\rho\) and \(U_t-(U_x/\rho)cU_t\).
Composing a sequence converging in local \(L^1\) with these inverses gives local \(L^1\) convergence to composition with the limit inverse.
Indeed preimage lengths for intervals are bounded by twice their lengths (extend by open interval covers), and one can approximate the limiting function by continuous smooth functions in \(L^1\) by Appendix~\ref{app:smooth}. All required preimages stay in a fixed larger compact set by the uniform lower slope.
This proves the formulas.
In particular \(p_t+F(p)_y=0\).
For each \(C^2\) convex entropy pair \((\eta,q)\) of the original system the transformed inequality has density \(\eta(u)/\rho\) and flux \(q(u)-(\eta(u)/\rho)c f(u)\).
Use a test \(\psi(t,x+cU)\) in the old inequality, first with smoothed \(U\), then pass as above and make the spatial substitution \(dy=\rho\,dx\).
This substitution holds first for intervals by the increment identity and then for integrable functions by step approximation or integration on each slice.
For compatibility write \(E=\eta/\rho\).
Since \(dp=(I-pc)\,du/\rho\), we have \(D_pE(I-pc)=D_u\eta-Ec\).
Hence
\[
 D_pE\,dF=(D_u\eta-Ec)\,df-(cf)\,dE=d(q-Ecf).
\]

Writing \(A=Df(0)\), the quadratic correction to \(Ap+\tfrac12 D^2 f(0)[p,p]\) is \(Ap(cp)-p(cAp)\).
In component \(i\) this correction has mixed coefficient \((\ell_i-\ell_j)c_j\) and no pure quadratic term.
Consequently
\[
 F(0)=0,\qquad DF(0)=A,\qquad \partial_{ii}F_i(0)>0,\qquad D^2F(0)[e_1,e_2]=0.
\] Strict hyperbolicity and genuine nonlinearity persist locally and \(F\) is \(C^4\).

\subsection{Riemann coordinates and a convex entropy}
For either normalized flux there are \(C^3\) Riemann coordinates \(w\), \(w(0)=0,\ Dw(0)=I\), with \(w_i\) constant on the other family curves.
Indeed take \(w_i\) to be the initial coordinate on the \(i\)-axis from which the integral curve of the \(j\)-eigenvector starts.
The local flow theorem for \(C^k\) vector fields, \(k\ge1\), gives \(C^k\) dependence on the initial value and both times \cite[Theorem~2.10]{Te}. Here the field is \(C^3\), so we obtain a \(C^3\) map of initial coordinate and flow time with columns \(e_i,e_j\) at zero.
Local inversion gives the coordinate.
In these coordinates the eigenvalues \(\lambda_i\) have \(\partial_{w_i}\lambda_i>0\).

To apply small variation uniqueness in Section~\ref{sec:fronts}, we need one strictly convex entropy.
We first construct it for the original normalized flux.
The compatibility \(q_i=\lambda_i \eta_i\) in \(w\) coordinates (subscripts here denote derivatives) reduces to
\[
 \eta_{12}=a_1\eta_1+a_2\eta_2,\qquad
 a_1=-\partial_2\lambda_1/(\lambda_1-\lambda_2),\qquad
 a_2=\partial_1\lambda_2/(\lambda_1-\lambda_2).
\]
On a small square about zero seek the entropy gradient \(h=(h_1,h_2)\) in these coordinates by solving
\[
 h_1=w_1+\int_0^{w_2} (a_1h_1+a_2h_2)(w_1,s)\,ds,\qquad
 h_2=w_2+\int_0^{w_1} (a_1h_1+a_2h_2)(s,w_2)\,ds.
\]
In the norm \(\|h\|_\infty+\epsilon\|\nabla h\|_\infty\) on the square of radius \(\epsilon\), the linear part has norm \(O(\epsilon)\) by differentiating (the \(a_i\) and first derivatives are bounded). Iterates of this affine equation converge with their derivatives by geometric summation.
Uniform convergence of derivatives gives differentiability of the limit by segment integration.
Since \(\partial_2 h_1=\partial_1 h_2\), integration along the two coordinate axes in succession yields \(\eta\) with that gradient, and the same rectangle identity gives \(q\).
At the center the gradient vanishes and the Hessian is the identity, also in state variables.
Taking \(\eta(0)=0\), the transformed entropy has the same Hessian at zero.
On a common small convex ball each gives a uniform quadratic lower support bound by integration on segments.
Thus our original entropy hypothesis supplies the transformed inequality for this pair.
We use only this inequality in the comparison argument.

\subsection{Data on a rescaled time interval}\label{sec:data}
In the new coordinates, both potentials agree initially because the old primitives and hence both initial spatial maps agree.
Each has bounded time derivative.
Write \(p,\widetilde p\) for the two transformed states. Comparing the potentials at the same \(y\), we find that \(W(t,y)=V(t,y)-\widetilde V(t,y)\) satisfies
\[
 \|W(t)\|_\infty\le C r t,\qquad W_y=p-\widetilde p,\qquad
 \|p(t)\|_\infty\le C r,\quad \operatorname{TV}(p(t);I)\le C(r+|I|/t)
\]
and the same state bounds hold for \(\widetilde p\).
Indeed monotone reparametrization does not increase variation over the corresponding preimage interval.
Its length is at most \(2|I|\), and the state map is Lipschitz.
The time continuity in Appendix~\ref{app:traces} extends the estimates to all positive times.
It suffices to prove \(W=0\), since \(x=y-cV(t,y)\) then recovers identical old coordinates and primitives.

In the rest of the proof use \(u,v,x\) for the transformed states and space variable, \(F\) for the flux.
We compare over an elapsed time interval \([0,T]\) with \(T\) fixed after rescaling away from the initial time.
Cutting off the states on a bounded interval in the rescaled variables gives the following auxiliary problem.
The data at elapsed time zero are compactly supported and for fixed \(K\ge 1\) satisfy
\[
 \|u\|_\infty\le Kr,\quad \operatorname{TV}(u;\mathbb R)\le K,\quad
 \operatorname{TV}(u;I)\le K(r+|I|) \quad\hbox{on every interval }I. \tag{1}\label{eq:1}
\]
Constants denoted by \(C_K\) below may also depend on \(T\) and the flux, but never on support location, the mesh, the number of test intervals or \(r\).
Smallness of \(r\) can depend on \(K,T\).
We fix a speed \(L>1\) larger by at least two than the absolute values of all physical front speeds and all eigenvalues of the averaged flux Jacobians in the small neighborhood, reserving \((L-1,L)\) for auxiliary fronts.

\section{Front tracking and local identification}\label{sec:fronts}
\subsection{Waves of the normalized system}\label{sec:waves}
To compare solutions we first need finite approximations on a fixed time interval.
The total variation \(K\) in (1) can be large.
We shall use the small variation in intervals of length \(O(r)\) to control the interactions within one family.

Use the Riemann coordinates of \(F\). A signed \(i\)-wave of size \(s\) from \(w\) ends at
\[
 \Psi_i(w,s)=w+s e_i+\Phi_i(w,s)e_j,\quad j\ne i .
\]
For \(s\ge0\) take \(\Phi_i=0\), a rarefaction.
For \(s<0\) take a shock satisfying the Rankine--Hugoniot equation.
To see the regularity, use the secant
\[
 {\cal A}(u,v)=\int_0^1 DF(v+\theta(u-v))\,d\theta .
\]
Let its eigenvalues be \(\mu_1<\mu_2\) and eigenvectors \(R_i=e_i+\beta_i e_j\), \(i\ne j\), with the same normalization as for \(Df\) at the beginning of Section~\ref{sec:coord}. They are symmetric in the two arguments and \(C^3\). A shock curve is given locally by
\(v=u+\tau R_i(u,v)\), speed \(\mu_i(u,v)\).
Local inversion and the positive derivative of \(w_i\) in that direction give the \(C^3\) curve parametrized by \(s=\Delta w_i\).
Its first two derivatives at \(\tau=0\) coincide with the rarefaction curve parametrized by the same physical coordinate increment.
Indeed \(2D_2R_i(u,u)=D(R_i(\cdot,\cdot)|_{\rm diagonal})(u)\) and the latter directional derivative along the eigenvector gives the second derivative of the integral curve.
Thus the shock-side \(\Phi_i,\partial_s\Phi_i,\partial_{ss}\Phi_i\) vanish at zero, uniformly in \(w\), giving
\[
 |\Phi_i|\le C |s|^3,\quad |\partial_{ss}\Phi_i|\le C|s|,\quad
 |\partial_w\Phi_i|\le\omega(|s|)|s|^2,\quad \omega(b)\longrightarrow0. \tag{2}\label{eq:2}
\]
The last estimate follows by continuity of the mixed third derivatives on the shock side.
The joined curve is \(C^2\).
The speed of a negative shock lies strictly between the endpoint eigenvalues, with distances comparable to \(|s|\), since its linear term is half the eigenvalue increment and the genuine derivative is bounded below.
Such a shock respects our convex entropy.
With left state \(u\) fixed and right state \(v(s)\), differentiate
\(q(v)-q(u)-b(s)(\eta(v)-\eta(u))\), where \(b\) is the shock speed and \(\eta,q\) are now the transformed pair.
Its derivative equals
\(b'(s)(D\eta(v)(v-u)-\eta(v)+\eta(u))\ge0\) by the jump equation and the speed expansion \(b'(s)>0\).
Integrating to negative \(s\) gives the entropy sign.

Successive waves of families 1 and 2 solve the small Riemann problem, since their end-state map in the two strengths has derivative the identity at zero in \(w\) coordinates.
Its inverse has bounded derivative uniformly in a smaller closed neighborhood by local inversion.
In particular initial total and local absolute strengths are bounded by fixed multiples of the corresponding variations of the data.

\subsection{Interaction estimates}\label{sec:interaction}
Suppose temporarily the states and all strengths are at most \(B r\) in size, with \(B\) fixed, allowing fixed multiples for the outgoing trial states.
At a binary interaction of strengths \(s,t\), measure discrepancies by summing absolute changes from unaltered distinct waves in outgoing order, or from a single wave of size \(s+t\) for two of the same family.
For different families the error is \(o_B(r)|st|\), for equal families it is \(C(|s|+|t|)|st|\).
Here \(o_B(r)/r\to0\) for fixed \(B\).
Indeed commuting distinct wave maps costs at most
\[
 C\big(\omega(|s|)|s|^2 |t|+\omega(|t|)|t|^2 |s|\big)
\]
by (2), and composing two of one family costs a base change bounded in this way plus the second difference of \(\Phi_i\) in \(s\), bounded by integrating \(\partial_{ss}\Phi_i\) on a rectangle with sides \(|s|,|t|\) (signed integration also for negative parameters). Apply the inverse bound for the two-wave solver.
Commuting a translation of the \(w\)-state by a vector of norm \(t\) with a physical wave costs at most \(C\omega(|s|)|s|^2 t\).
These bounds also control the changes in absolute strengths relative to the proposed outgoing waves, since absolute value is Lipschitz.
In the sum \(s+t\), opposite signs can cancel. A rarefaction fan has total strength its positive size.

\subsection{The approximate solutions}\label{sec:rules}
Approximate (1) by compactly supported finite step data of mesh tending to zero by cell averaging (Appendix~\ref{app:variation}), retaining (1) with enlarged \(K\).
Take \(h>0\) tending to zero and \(h<r\), and an integer \(N\ge2\).
Start all Riemann fronts at generation 1. Split each initial or newly created positive wave into consecutive equal strengths at most \(h\), using the least positive number of pieces.
The following rules use only binary meetings.
\begin{itemize}
\item At a crossing of distinct physical families solve the two-wave problem exactly.
The exiting wave in each family has the old generation and sign by the interaction estimates of Section~\ref{sec:interaction}. Keep it single, including if positive.
\item At a meeting of equal families with generations \(a,b\), \(\max(a,b)<N\), solve the two-wave problem exactly.
Keep a surviving main wave single with generation \(\min(a,b)\).
The emitted wave in the other family has generation \(1+\max(a,b)\) and is split as above if positive.
\item At an equal-family meeting with \(\max(a,b)=N\) continue a single wave of summed size and minimum generation and put the remaining state discrepancy into a faster auxiliary front, a translation in \(w\).
Its norm is at most \(C(|s|+|t|)|st|\) by the interaction estimates of Section~\ref{sec:interaction} before inverse comparison.
At a meeting of an auxiliary front with a physical front continue the latter unchanged in signed size and generation, then place the residual translation on the right.
Merge two meeting translations by addition.
Assign all auxiliary fronts generation \(N+1\) and take their strength to be translation norm.
Drop zero waves throughout.
\item Perturb shock speeds by less than \(h\), preserving the strict inequalities between the shock and the two endpoint speeds.
Let each positive front travel at its right-state speed plus a strictly positive perturbation less than \(h\), preserving strict increasing speed order for adjacent positive fronts of one family.
Give auxiliary fronts speeds in \((L-1,L)\).
Arbitrary binary choices within these restrictions will satisfy the estimates below.
We justify the speed choices in Section~\ref{sec:finite}.
\end{itemize}

\subsection{Counting portions of waves}\label{sec:portion}
Consider any finite part of the construction obeying the temporary bound \(Br\) of Section~\ref{sec:interaction}. Partition absolute strength into portions, retaining as much as possible of the old strength of the same sign and family at a meeting.
At a merger use surviving portions of either incoming sign matching the output, discarding canceled material.
At a crossing preserve each family separately.
At an auxiliary merger retain as much norm as possible without tracking directions.
The portions remaining in one family go to at most one front, including at a merger.
Record excess strength as newly born.
In particular all material in a newly emitted fan is new.
The generation of retained material is the label of its outgoing front.
The mass born at each meeting is bounded by \(C_B r|st|\) by the interaction estimates of Section~\ref{sec:interaction}. Write \(P_*\) for the total mass ever born, including the starting strengths.
The latter have sum at most \(K_0\ge1\) fixed by (1).

Let \(I_*\) be the sum of products of incoming absolute strengths.
Any two portions meet at most once, by strict speed separation of different families or merging without later splitting for the same family.
For such a finite history subdivide all portions into finitely many smaller ones according to their retention histories.
Counting products of their lengths gives \(I_*\le P_*^2\).
Just before any new births the analogous bound including the current meeting uses only previously born mass.
Thus \(P_*\le2K_0\) inductively for \(4C_B r K_0<1\), by \(P_{\rm new}\le K_0+C_B r P_{\rm previous}^2\).
In particular total secondary births are \(O_{K,B}(r)\).

Let \(P_m\) count mass born at generation at least \(m\).
Retained material never increases generation.
Every birth counted for \(m\ge2\) has at least one participant at generation \(\ge m-1\).
Hence
\(P_m\le C_B r P_{m-1}P_*\) by the same counting.
For \(r\) small the factor is at most \(1/2\).
In particular the total of all auxiliary births, including increments at subsequent crossings, is at most \(2K_0\,2^{-N}\).
This is a bound on mass, with no factor for the number of fronts.

\subsection{Thin regions and the amplitude bound}
On the temporary bound, every physical front of family \(i\) stays within speed \(C_B r\) of \(\ell_i\).
Thus the sum of strengths of that family in any interval \(J\) at any time is bounded by the initial strength in its translate enlarged by \(C_B rT\) on either side plus all secondary births.
Indeed, retained portions stay in that family even across mergers.
Consequently the bound is \(C_{K,B}(r+|J|)\).
For any original portion of family \(i\), every other original portion of that family which meets it started within \(2C_B r T\) of it.
Summing products, and allowing all pairs involving later births at cost \(P_* O_{K,B}(r)\), shows that the total same-family physical product is \(O_{K,B}(r)\).

It follows that the sum of the absolute interaction errors in Section~\ref{sec:interaction} and of the newly introduced translations is \(o_{K,B}(r)\).
Indeed same-family costs are at most \(C_B r\) times the last product bound, all different-family and translation commutations cost \(o_B(r)\) times the bounded total product, and auxiliary mergers add no norm.
There are no translations initially.
At a fixed time, \(w_i\) up to error \(O_B(r^2)P_*+o_{K,B}(r)\) equals the signed partial sum of \(i\)-strengths from the left, by (2) for every other physical front.
The range of such partial sums enlarges at meetings by at most the sum of the absolute discrepancies just bounded.
Indeed the error-free operations preserve order in one family, replace consecutive entries by their sum or insert a zero.
Splitting a positive emitted wave gives intermediate partial sums between its extreme values.
The initial partial sums have absolute bound \(C_* r\), \(C_*\) independent of \(B\), since the initial states have this bound, the initial fans and intermediate states have amplitude \(O_K(r)\), and the cubic discrepancy sums to \(O_K(r^2)\).

Choose \(B\) first larger than ten times the constants bounding the resulting states and their coordinate differences from \(C_*r\), including equivalence of the fixed coordinates.
Now take \(r\) small for this \(B,K,T\).
These estimates close the temporary bound strictly.
More precisely, at a first possible exit the incoming states satisfy the bound, so the trial Riemann solver and all its inserted states and strengths are within a fixed multiple of \(Br\) by Section~\ref{sec:waves}, sufficient for the interaction estimates of Section~\ref{sec:interaction} with enlarged constants.
The count of portions and the same-family estimate up to that meeting use only the entering histories.
The partial sum estimate after it then prevents the exit.
We henceforth absorb this fixed \(B\) in \(C_K\).
Thus every finite part of the construction satisfies
\[
 \begin{gathered}
 \text{amplitude}\le C_K r,\qquad P_*\le 2K_0,\\
 \sum_{x_\alpha(t)\in J}|\sigma_\alpha|\le C_K(r+|J|),\qquad
 \text{total secondary births}\le C_K r,
 \end{gathered} \tag{3}\label{eq:3}
\]
where \(\sigma_\alpha\) is signed physical strength or auxiliary norm.

A positive front remains of size at most \(2h\).
Two positive fronts of one family cannot meet under the speed rule.
Crossings multiply a positive strength by at most \(1+C_K r |t|\) with \(t\) the partner strength.
At a merger with a negative front a surviving positive strength does not increase, by the interaction estimates of Section~\ref{sec:interaction}. Along a continued positive trajectory the sum of transverse partner strengths is at most \(P_*\), since every such partner portion crosses at most once by speed separation.
The product of the factors is at most \(\exp(C_K r P_*)\le2\).
In particular no resplitting of transmitted positives is required.

\subsection{Bounds in a shrinking trapezoid}\label{sec:localcount}
We also need the local form of this count.
In a shrinking trapezoid with sides of slopes \(L,-L\), no front enters across a side.
At its bottom interval of length \(b\), the sum of strengths is at most \(C_K(r+b)\) by (3). Within this trapezoid, counting as original the portions at this bottom, the total mass ever present is at most \(C_K(r+b)\) by adding even all secondary births.
Products at meetings sum to at most \(C_K(r+b)^2\).
Total loss from cancellation is at most the mass ever present by portion counting.
These bounds also apply to any one-way crossings of a graph by one family, with the mass bound for the sum of their strengths.
Take slightly enlarged trapezoids to avoid boundary coincidences.

\subsection{Finiteness and choice of speeds}\label{sec:finite}
For fixed initial step data, \(h,N\), the number of fronts and events is bounded independently of speed choices obeying the rules in Section~\ref{sec:rules}. Regard continuations as trajectories, choosing the lower generation at a merger for counting fronts, independently of which portions survive.
New physical trajectories at generation \(m+1\) arise only at an equal-family meeting destroying at least one trajectory of generation \(m\), with at most \(1+C_K r/h\) pieces per birth event.
Induct from the finite initial count.
Auxiliary births at the cutoff similarly require destruction of a generation \(N\) trajectory.
Mergers decrease counts, and any two distinct-family trajectories can cross only once, also when one is auxiliary.
This bounds the number of events in any finite history and precludes accumulation.

There are finitely many combinatorial histories within this bound, since state maps and splitting counts do not depend on the times or speed perturbations.
In particular take positive perturbations on positive waves smaller than half the least possible positive right-speed difference between adjacent positive waves of one family in those histories, if there are such pairs.
That difference is strictly positive by genuine nonlinearity.
For this minimum it suffices to consider histories up to a possible first meeting of two positive fronts of the same family. The preceding bound on event counts uses only the allowed interactions before such a meeting. The speed choice then excludes the meeting itself.
The admissible open intervals of speeds allow exclusion of triple meetings.
On emitting fronts choose speeds in the required order avoiding intersections with already determined future intersections of any two continuing lines and avoid equal speeds of outgoing fronts.
At the same vertex emitted lines immediately separate, so cannot meet again without a further change.
The same choice at initial vertices and inductively at any distinct simultaneous events suffices.
Retain continuing lines away from the vertex.
Hence the algorithm can be carried out to \(T\).

\subsection{Compactness and errors in the conservation laws}\label{sec:residual}
Take \(h\to0\) with \(2^{-N}\le h\).
Each approximation is continuous as an \(L^1\) trajectory with Lipschitz constant \(C_K\) by summing absolute speed times jump size on the open intervals between vertices and using continuity there and at the finitely many vertices.
The supports on \([0,T]\) stay in one fixed interval enlarged by \(LT\).
By Appendix~\ref{app:variation} there are subsequences converging uniformly in time in \(L^1\), retaining (3) as state bounds up to fixed factors.
On a front of speed \(s\) write brackets for right minus left.
Then
\[
 |[F]-s[u]|\le C h|\sigma|\quad\hbox{on physical fronts},\qquad
 |[F]-s[u]|\le C|\sigma|\quad\hbox{on auxiliary fronts}.
\]
For shocks this is speed perturbation, for rarefactions it follows by integrating along the wave and using size at most \(2h\).
For the entropy pair the analogous upper bounds follow by Section~\ref{sec:waves} and compatibility.
The sum of these bounds over fronts at any regular time is \(O_K(h)\) by the generation bound of Section~\ref{sec:portion}. The weak residual tested against a compactly supported smooth function is the time integral of the jumps multiplied by test values, by integrating over the polygonal cells (or differentiating moving one-dimensional intervals), with no vertex atoms.
Thus the limits satisfy the equation and the chosen entropy inequality, since the state, flux and entropy terms converge in local \(L^1\) by the Lipschitz bounds on the state ball.
The cell averages converge to the initial data in \(L^1\).

For two approximations use the continuous primitive
\[
 W(t,x)=H_-+\int_{-\infty}^x (u-v)(t,z)\,dz \tag{4}\label{eq:4}
\]
for any constant vector \(H_-\).
It converges uniformly along convergent subsequences.
Its spatial derivative off the fronts is \(u-v\) and its time derivative there is \(-F(u)+F(v)+O_K(h)\), by summing the residuals to the left.
These formulas give a uniform Lipschitz bound including across fronts by continuity.
Throughout the comparison proofs we may translate one entire approximation by an arbitrarily small generic spatial shift, to avoid coincident edges and vertices on edges of the other.
Finite polygonality excludes only finitely many shifts for this purpose.
The effect tends to zero in \(L^1\) uniformly in time by (3) (each moving jump contributes its size times shift), and uniformly for (4) also by the state supremum.

\subsection{Identification on a cone}\label{sec:cone}
The limits just obtained must stand in for arbitrary solutions in the Glimm--Lax class.
We use the following uniqueness theorem only on small pieces of a positive-time slab, after extending the solutions to the whole line.
\begin{theorem}[Bressan and Guerra {\cite[arXiv v1, Theorem~1.1, (1.1)--(1.8)]{BG}}]\label{thm:bg}
For a strictly hyperbolic system in one space dimension on an open state set, suppose every field is genuinely nonlinear or linearly degenerate.
Suppose a \(C^2\) entropy pair satisfies \(Dq=D\eta Df\) and
\[
 \eta(v)-\eta(u)-D\eta(u)(v-u)\ge c_0|v-u|^2
\]
throughout the set for some \(c_0>0\).
Every entropy weak solution continuous from \([0,T]\) into the \(L^1\) semigroup domain \(\mathcal D\) coincides with the semigroup trajectory of its initial value.
\end{theorem}
Here the equation and the inequality for this entropy hold on the open strip with compactly supported tests and the initial value holds in \(L^1\).
The domain in this formulation contains all \(L^1\) functions of sufficiently small total variation around zero.
We will apply this theorem with flux \(F\) and the entropy constructed in Section~\ref{sec:coord}. To reach its domain we need the following extension.

\paragraph{Extension across a moving side.}
Fix \(P_0>L+1\).
On the region \(x<b+P_0 t,\ 0<t<S\), prescribe zero initial data and a BV boundary state \(g(t)\) with \(\sup |g|+\operatorname{TV}(g)\le\kappa\) sufficiently small.
There is a weak entropy solution there with the boundary flux of \(g\) in the weak formulation up to the side (Appendix~\ref{app:traces}) and with spatial variation and amplitude \(O(\kappa)\), uniformly in time.
Likewise on \(x>b-P_0t\).
Here only the chosen entropy is required.

Indeed approximate \(g\) by time cell averages extended by the right value at jumps.
Start the Riemann problem with right state \(g(0+)\) and zero left state at the left exterior's initial corner.
At each boundary jump join the old and new state by the same solver, all emitted fronts falling behind the boundary since their speeds are less than \(P_0\).
Thus the boundary trace up to the next jump is the new state.
On the right exterior interchange left and right, with every speed greater than \(-P_0\).
Generation-one strength introduced in total is \(O(\kappa)\) by the two-wave solver and the bound on variation of cell averages.
Use the rules of Section~\ref{sec:rules} with a fixed sufficiently small state neighborhood and the same \(h,N\).
The preceding count of portions applies if we count all prescribed introductions in the original mass.
Explicitly the errors of Section~\ref{sec:interaction} are bounded by a fixed constant times \(|st|\) on that neighborhood, so \(P_*\le 2C\kappa\) follows inductively from \(P_{\rm new}\le C\kappa+C'P_{\rm previous}^2\).
This keeps all states in the prescribed neighborhood by summing from the zero tail.
It also gives a generation ratio at most \(1/2\) by shrinking \(\kappa\).
The positive size bound follows by the product argument following (3) with exponent \(O(\kappa)\).
The finite construction in Section~\ref{sec:finite} permits finitely many specified start events, since the moving side outruns all waves.
Extend by zero outside the region for compactness, counting the cut at the side as an extra jump, with \(L^1\) time continuity at boundary emissions.
Pass to the limit as in Section~\ref{sec:residual}, retaining the boundary terms by the \(L^1\) convergence of \(g\)'s approximations, and using (for entropy) the pair relative to the zero values by subtracting constants.
This proves precisely the weak identities needed for gluing, without requiring convergence of pointwise traces in the limit.
The extensions by zero are continuous in \(L^1\) in time.

\begin{lemma}\label{lem:cone}
Suppose two locally \(L^1\)-continuous weak solutions for \(F\) on \([0,T]\), satisfying the chosen entropy inequality, have amplitude at most \(C_K r\) and variation on each interval at most \(C_K(r+|I|)\), and share initial values on an open interval \(I_0\).
Then they agree where the distance to its complement is greater than \(\Lambda t\), for \(\Lambda=4P_0\), provided \(r\) is sufficiently small for the fixed \(K,T\).

\end{lemma}
\begin{proof}
Take a time step \(s\le s_0\) and any point \(x\) whose interval of radius \(4P_0s\) lies in the region of agreement at the step's start.
From the left band \((x-3P_0s,x-2P_0s)\) choose a starting position for a line of slope \(P_0\), and from the right band \((x+2P_0s,x+3P_0s)\) one for slope \(-P_0\).
By the sloping trace estimate of Appendix~\ref{app:traces} applied to both solutions on these bands we can choose the same lines for the two solutions with sum of trace variations \(O_K(r+s_0)\) on each line, since the averaging length is \(P_0s\).
All sides have the strong spatial traces specified there.
The interior width stays at least \(2P_0s\).
For each solution fill the exterior by the preceding construction for its own trace and zero exterior initial values.
Interior and exterior boundary terms cancel exactly because both use the relative flux of the same trace.
The glued functions have compact support, are \(L^1\)-continuous (the moving cut changes length by at most the speed times elapsed time), and have variation \(O_K(r+s_0)\), including possible jumps at the two cuts by the amplitude bounds.
They have identical initial values.
Choose \(s_0,r\) so the variation lies in the domain of Theorem~\ref{thm:bg} and the state range stays in the convex ball fixed in Section~\ref{sec:coord}. All equations and the entropy inequality hold on the open strip.
Theorem~\ref{thm:bg} gives equality in the inner interval at the step's end.
Using a countable subcover of the intervals about such \(x\) (choose rational subintervals) yields the claim for one step.
Iterate over steps of length at most \(s_0\), including a residual step, with the agreement interval shortened by \(4P_0s\) on each side.
This proves the claim.
Primitive differences with identical initial normalization on \(I_0\) also agree there in the shrinking region, since their gradients agree and the region is connected, using Appendix~\ref{app:smooth} and continuity to the base.

\end{proof}

Thus the front tracking limits of any data cut from positive times can be used on these smaller cones.
For auxiliary data satisfying (1) any two such limits agree on the whole line by the same argument.
The use of Theorem~\ref{thm:bg} is confined to the global extensions of small variation.

\section{A maximum estimate for the primitive difference}\label{sec:max}
For two limits obtained from (1), let \(W\) be the primitive difference (4) and put
\[
 M(t)=\max_{i=1,2}\sup_{x\in\mathbb R}|W_i(t,x)|.
\]
We shall bound \(M\) by a multiple of \(M(0)\) on \([0,T]\).
The multiple may depend badly on \(T\).
In Section~\ref{sec:increments} we use this estimate only for a small remainder.
The problem is to control one component of the primitive along a characteristic despite the coupling to the other component.

\subsection{A constrained flux minimum}
For \(i\ne j\) and a speed \(p\) near \(\ell_i\) write \(G(z,p)=F(z)-pz\).
With \(G_j=g\) fixed we may solve for \(z_j\) as a \(C^4\) function of \(z_i,p,g\) because \(\partial_j F_j-p\) stays away from zero.
As a function of \(z_i\) the reduced \(G_i\) has derivative
\[
 \frac{\det(DF(z)-p I)}{\partial_j F_j(z)-p}
\]
and second derivative \(\partial_{ii}F_i(0)>0\) at the center with \(p=\ell_i,g=0\).
On a fixed small product neighborhood it is strictly convex with a unique interior local minimum given by \(\lambda_i(z)=p\), by the implicit function theorem.
The minimizer is \(C^3\) in \(p,g\). Write \(m(p,g)\) for the resulting \(C^3\) minimum value.
It has \(m_g(\ell_i,0)=0\), since \(\partial_j F_i(0)=0\).
For any two states under (3) and \(|p-\ell_i|\le C_K r\), let
\[
 b(p,g_1,g_2)=\int_0^1 m_g(p,g_2+\theta(g_1-g_2))\,d\theta,\qquad
 g_1=G_j(u,p),\quad g_2=G_j(v,p).
\]
Then \(|b|\le C_K r\) and its derivatives in the three arguments are bounded uniformly.
If \(p=\lambda_i(u)\), then
\[
 -G_i(u,p)+G_i(v,p)\ \ge\ b(-G_j(u,p)+G_j(v,p)).
\]
For \(p=\lambda_i(v)\) the inequality reverses.
These comparisons use the minimum at one of the two actual states, with all segments in the fixed neighborhood.

\subsection{Backward curves in one solution}
Fix a time slice of length \(s\) and a target in its top.
Work first on finite approximations.
Through a dense set of top points draw a polygonal curve backwards at speed \(p=\lambda_i(u)\) in each open cell.
At a negative \(i\)-shock both velocities point toward the shock forward in time by the strict speed inequalities, so it cannot be reached backwards.
At a positive \(i\)-front both velocities are strictly below the front speed, so it is crossed only in one direction.
At other fronts there is strict transverse separation.
Thus the path crosses finitely many edges, with no vertex for generic top points.
Indeed each edge segment has a unique crossing direction (or is inaccessible). The maps between transverse intersection points and successive edges along constant-speed lines are affine and injective, also for the initial projection from the horizontal top.
Thus vertex hits, including the top vertices, exclude only finitely many points for a fixed finite history.
The same construction uses \(v\).

Use a shrinking trapezoid of slope \(L\) containing the path with room on either side, of bottom length \(O_L(s)\), for example top radius \(2Ls\).
Each family crosses the path at most once per retained portion by the stated directions.
Hence the total of strengths crossed is \(C_K(r+s)\) or less by the trapezoid estimate in Section~\ref{sec:localcount}, and
\[
 \operatorname{TV}(p)+\operatorname{TV}(G_j(u,p))\le C_K(r+s). \tag{5}\label{eq:5}
\]
Here variation is taken along the curve, with one-sided limits at its finitely many changes.

\subsection{Repeated crossings of the other solution}
A path \(\gamma\) of \(u\) may cross the same front of \(v\) many times.
The relative flux only requires a bound weighted by the relative speed.
To obtain it, translate the entire second approximation by a generic offset \(|\delta|\le\sqrt h\).
In this paragraph \(v\) denotes that translate.
At its physical crossings we claim
\[
 \sum |\sigma|\,|s_\alpha-p|\ \le C_K(r+s)+o_h(1), \tag{6}\label{eq:6}
\]
for some such offset, with \(s_\alpha\) the actual physical front speed.
The same bound holds for the sum of the trace jumps of \(G_j(v,p)\) due to crossings, including auxiliary ones.
Estimates are uniform in the path and \(s\le T\).

Here are the details.
For each physical edge set \(b_\alpha=\lambda_k(v^-)\) if the edge is a positive \(k\)-wave, and use its exact Rankine--Hugoniot speed for a negative one.
In particular \(|b_\alpha-s_\alpha|\le C h\).
Writing \(x_{\rm left}(t)\) for the trapezoid's left boundary, use the signed sum over physical fronts
\[
 \sum_{x_{\rm left}(t)<x_\alpha(t)<\gamma(t)}
       |\sigma_\alpha|\, (b_\alpha-p(t)).
\]
Its size is \(O_K(r+s)\).
Crossings of the left boundary charge \(O_K(r+s)\) since it outruns all waves and sweeps past each portion at most once.
Changes of \(p\) cost at most \(C_K(r+s)\operatorname{TV}(p)\).
The total changes at vertices inside this strip are \(O_K(r+s)\), as follows.

At a crossing of different families the unperturbed speeds of the continued fronts change by at most \(C\) times the partner strength by smoothness of the corresponding speed and the interaction estimates of Section~\ref{sec:interaction}. Thus the change in the signed sum is \(O(|\sigma\tau|)\), with \(\tau\) the partner.
This also applies at auxiliary crossings because the translated base changes by at most \(C|\tau|\).
At an equal-family meeting let \(a\ge b_0\) denote the two absolute strengths.
If the signs agree the main speed changes from that of the larger front by \(O(b_0)\) (base or size changes by \(O(b_0)\)), and the two incoming speeds differ by \(O(a)\).
The new family and the discrepancy cost \(O(a b_0)\).
If the signs differ, one may charge an additional \(O(b_0)\) for cancellation.
For \(a>2b_0\) the large wave retains its sign and the same speed estimate applies.
For \(a\le2b_0\) all terms are \(O(b_0)\).
The canceled mass is at least \(b_0\) up to the \(O(a b_0)\) discrepancy by the retention convention.
Thus the product and cancellation bounds of Section~\ref{sec:localcount} sum the changes, including cutoff meetings.
Using the unperturbed speeds in the sum avoids an error at each vertex.

At a path crossing the change in the signed sum is at most
\(-|\sigma||s_\alpha-p|+C h|\sigma|\), since a faster front leaves the left side.
To sum the last errors, average over \(\delta\).
For any edge with time interval \(I_\alpha\), the integral over offsets of its number of crossings is bounded by \(\int_{I_\alpha} |p-s_\alpha|\,dt\), restricted to the slice.
Indeed this counts the lengths of the images of the affine pieces of \(\gamma(t)-x_\alpha(t)\), ignoring finitely many exceptional offsets.
Therefore the average of \(h\sum_{\rm crossings}|\sigma|\) is at most \(C_K\sqrt h\) by the uniform instantaneous mass bound.
Choose a generic offset with at most twice this average bound.
Generic offsets avoid coincidence, path corners on edges and vertex crossings.
If the side itself has an exceptional vertex, move it slightly within the available margin.
This proves (6). The jumps of \(G_j(v,p)\) at physical crossings are bounded by \(C|\sigma|(|s_\alpha-p|+h)\) by the conservation error estimate in Section~\ref{sec:residual}. Auxiliary crossings are one-way with total strength \(O_K(h)\) by the generation bound in Section~\ref{sec:portion}.
Recall the divided difference \(b=b(p,G_j(u,p),G_j(v,p))\) of the minimum value. The jumps just estimated and (5) bound the variation of all three arguments along the curve. By the bounded derivatives of \(b\) and its pointwise bound we obtain
\[
 \sup|b|+\operatorname{TV}(b)\le C_K(r+s+\sqrt h) . \tag{7}\label{eq:7}
\]
The translation can depend on the path.
It changes (4) everywhere by at most \(C_K\sqrt h\), because its integrated contribution is an integral over an interval of length \(|\delta|\).

\subsection{Integration along the curves}
Along \(\gamma\), (4) for the translated pair has derivative \(-G(u,p)+G(v,p)+O_K(h)\) off the crossings.
The constrained minimum bounds the \(i\)-component from below by \(b\) times the \(j\)-component derivative up to \(O_K(h)\).
Integrating on the open edges and collecting endpoint terms bounds the possible decrease of \(W_i\) by
\((2\sup |b|+\operatorname{TV}(b))\sup |W_j|+O_K(hT)\).
Use the path of the other solution, translating the first, for the upper inequality.
Return to \(M(t)\) for the original unshifted pair.
Continuity gives, also at excluded targets,
\[
 M(t+s)\le M(t)+C_K(r+s+\sqrt h)\sup_{t\le t'\le t+s}M(t')+C_K\sqrt h .
\]
This holds for every shorter slice as well.
Choose \(s_0,r\) small for fixed \(K,T\), then \(h\) small so the middle coefficient for \(s\le s_0\) is at most \(1/2\).
Take the supremum over those shorter slices and iterate finitely many times up to \(T\), then pass to the limits of the approximations.
This proves the following estimate.

\begin{proposition}\label{prop:max}
Given \(K,T\), for sufficiently small \(r\) the two limits with data satisfying (1) obey
\[
 \sup_{0\le t\le T} M(t)\le C_K M(0). \tag{8}\label{eq:8}
\]
The constant is independent of the choice of \(H_-\) in (4).
\end{proposition}

\section{Transport of the signed difference}\label{sec:transport}
We seek to compare the increments of \(W\) on many disjoint intervals at once.
Each increment is the integral of a signed difference.
We will split this difference into the two characteristic components of an averaged Jacobian.
The integral of a component between two of its characteristics changes only by flux errors.
Our purpose here is to bound their total by \(O_K(r)\) times the initial \(L^1\) distance, up to an error vanishing with the mesh.

\subsection{Relative fluxes at a front}
Superimpose the two approximations after the generic translation described in Section~\ref{sec:residual}. Recall that \(R_i,\mu_i\) are the normalized eigenvectors and eigenvalues of the secant matrix \({\cal A}\) of Section~\ref{sec:waves}. Put \(z=u-v\) and define \(\alpha_i\) uniquely by
\[
 z=\sum_i R_i(u,v)\alpha_i,\qquad F(u)-F(v)=\sum_i\mu_i R_i\alpha_i .
\]
Then \(\sum|\alpha_i|\) is uniformly equivalent to \(|z|\) and \(|z_i-\alpha_i|\le C_K r|z|\).
Write \(D(t)=\int\sum|\alpha_i|\,dx,\ D_*=\sup_{0\le t\le T}D(t)\).
All these quantities except \(D_*\) are either piecewise constant fields or, for \(D\), continuous piecewise affine functions in time.
For a physical \(k\)-front of speed \(s\) and signed size \(\sigma\), let \(j\ne k\).
Superscripts \(-,+\) indicate left and right spatial traces.
Use the notation
\[
 d_i=\mu_i-s,\quad B_i=d_i\alpha_i,\quad
 X_e=|\sigma|(|\alpha_j^-|+|\alpha_j^+|),\qquad
 Y_e=|\sigma|(|B_k^-|+|B_k^+|).
\]
Here \(e\) denotes the edge in the overlay.
Along a \(k\)-front, \(d_j\) has fixed sign that of \(\ell_j-\ell_k\), and magnitude bounded below uniformly.
Also
\[
 |[R_k]|\le C|\sigma|,\quad |[R_j]|\le C_K r|\sigma|,\qquad
 [\mu_k]=c_e\sigma,\quad 0<c_*\le c_e\le C. \tag{9}\label{eq:9}
\]
Indeed the changing state increment is \(\sigma(e_k+O_K(r))\) by Section~\ref{sec:waves} and \(Dw(0)=I\).
At the diagonal center either partial derivative of \({\cal A}\) in direction \(e_k\) is \(D^2F(0)[e_k,\cdot]/2\).
Its \(j\)-column vanishes by the mixed derivative cancellation in Section~\ref{sec:coord}. Differentiation of the eigenvector equation with the constant normalization therefore gives zero derivative of \(R_j\), while the derivative of \(\mu_k\) is \(\partial_{kk}F_k(0)/2>0\).
Integrate along the increment using \(C^2\) smoothness.
For an auxiliary edge the jumps of the states and of all the smooth functions of the states just used are at most \(C|\sigma|\).

\paragraph{Jumps of the signed flux and of its two parts.}
At a physical edge subtract the two conservation laws and use the residual estimate of Section~\ref{sec:residual} to get \(|[\sum_i R_i B_i]|\le Ch|\sigma|\).
In vector notation with columns \(R_i\), write the jump as \(R^+[B]+[R]B^-\).
By (9) the second term costs at most \(C_K(Y_e+rX_e)\).
Inverting \(R^+\) gives the estimate
\[
 E_e=Y_e+rX_e+h|\sigma|,\qquad |[B_k]|+|[B_j]|\le C_K E_e. \tag{10}\label{eq:10}
\]
For a scalar \(\alpha\) let \(\alpha_{\rm pos}=\max(\alpha,0)\) and \(\alpha_{\rm neg}=\max(-\alpha,0)\).
If \(a\) denotes either part of \(\alpha_i\), with the choice fixed across the edge, we also have the one-sided bound
\[
 [d_i a]\le C_K E_e .
\] Indeed if \(d_i\) has one sign, the positive and negative parts of the signed flux, up to signs, give the assertion by Lipschitz continuity.
For \(d_i^-\ge0\ge d_i^+\) these jumps of nonnegative densities are nonpositive. A strict expansion \(d_i^-<0<d_i^+\) occurs only in family \(k\) on a positive front by (9). If \(\alpha_i\) keeps its sign, use (10), taking the identical zero part separately.
If \(\alpha_i\) changes sign then both its magnitudes are at most \(C|\sigma|\), by Lipschitz continuity and the opposite signs.
Also \(|d_i^\pm|\le C|\sigma|\), so the cost is at most \(C|\sigma|^2\le Ch|\sigma|\).
Zero traces satisfy the same estimates.
On auxiliary edges take \(E_e=|\sigma|\) for all these inequalities.

\paragraph{The sign of the relative speed.}
Let \(\epsilon_e=1\) at a front of \(u\), \(-1\) at a front of \(v\).
At a physical \(k\)-edge
\[
 d_k^-=-\epsilon_e c_-\alpha_k^+ + O_K(r|\alpha_j^+|+h),\qquad
 d_k^+=-\epsilon_e c_+\alpha_k^- + O_K(r|\alpha_j^-|+h), \tag{11}\label{eq:11}
\]
with \(c_\pm\) uniformly positive and bounded.
For a front of \(u\),
\(s=\mu_k(u^-,u^+)+O(h)\) for either kind of front by the shock speed formula and the bound \(2h\) on positive fronts.
Subtract this from \(\mu_k(u^-,v)\) using the increment \(v-u^+=-\sum_i R_i(u^+,v)\alpha_i^+\).
Along that segment the directional derivative on the fixed \(R_k\) is positive by the computation at the center in (9), and on the fixed \(R_j\) it is \(O_K(r)\) by the mixed Hessian cancellation.
The right trace uses symmetry of \(\mu_k\).
At a \(v\)-front exchange \(u,v\), reversing \(\alpha\).
Moreover
\[
 |\alpha_k^+-\alpha_k^-|\ge c|\sigma| \tag{12}\label{eq:12}
\]
with \({\rm sign}[\alpha_k]=\epsilon_e\,{\rm sign}(\sigma)\), because the derivative of the \(k\)-coefficient in the changing state direction is \(\epsilon_e+O_K(r)\) along the normalized increment in (9).

\subsection{Integration with weights}
Set
\[
 X=\int_0^T\sum_{\rm physical} X_e\,dt,\quad
 Y=\int_0^T\sum_{\rm physical} Y_e\,dt,\quad E=Y+rX+h .
\]
Then \(\int\sum_e E_e\,dt\le C_K E\).
For either part \(a\) of \(\alpha_i\), integrate a nonnegative weight \(A\) times \(a\) in \(x\).
If \(A\) is piecewise constant on polygons with finitely many edges, the derivative between event times is
\[
 \frac{d}{dt}\int A a\,dx=\sum_e [ A(\mu_i-s_e)a ] , \tag{13}\label{eq:13}
\]
including the weight boundaries with their speeds.
This follows by summing moving endpoints and adding the telescoping flux \(A\mu_i a\) over all cells.
At horizontal changes of \(A\) add \(\int [A]_{\rm time}a\,dx\), since the state fields are continuous in \(L^1\) through vertices.
With \(A=1\) we obtain
\[
 D_* \le D(0)+C_K E. \tag{14}\label{eq:14}
\]

\subsection{Waves of the other family}
For mode 1 count with weight \(A\) all absolute physical strengths of family 2 lying to the left of the point, in both solutions.
For mode 2 count family 1 to the right.
These are nonnegative weights at most \(C_K\), with total positive time jumps in supremum bounded by \(C_K r\) by the secondary births in (3). To see the latter, across a vertex away from its position every counted front at the vertex is included together or excluded together.
The increase in total strength of any family is bounded by its new mass.
In (13) write
\[
 [A d_i a]=A^- [d_i a]+[A]d_i^+ a^+ = A^+ [d_i a]+[A]d_i^- a^- .
\]
The second terms at an opposite physical front, averaged, are at most \(-c|\sigma|(a^-+a^+)\) by speed separation.
At all other fronts the weight has no spatial jump.
Sum both parts and modes, use the one-sided bound after (10) and nonnegativity of the final integral, to get
\[
 X\le C_K\{D(0)+ E + rD_*\}. \tag{15}\label{eq:15}
\]

\subsection{Short intervals for waves of the same family}
For the same family the relative speed need not have a fixed sign.
It is, however, of order \(r\).
Thus we can shorten the intervals on which we count the approaching waves.
This will give a weight of order \(r\), even when the total variation is large.

Fix the part indexed by \(\delta=1\) for positive and \(-1\) for negative.
For each physical \(i\)-front at \(x_e(t)\) give weight \(|\sigma|\) on a single interval of length \(R(t)=H r(T-t)\) immediately to the right if \(\delta\epsilon_e=1\), to the left otherwise.
Add these weights to form \(A\).
Here \(H\) exceeds the uniform upper bound for \(|\mu_i-s_e|/r\) on all pairs of cells and physical \(i\)-edges by the speed choices and (3). Thus \(0\le A\le C_K r\) by (3). At the far end of each interval the contribution \([A](\mu_i-s_{\rm end})a\) from that end is nonpositive.
At a right end \([A]<0\), \(s_{\rm end}=s_e-Hr\), at a left end \([A]>0\), \(s_{\rm end}=s_e+Hr\).
End contributions can be separated by linearity.
Take \(H\) outside finitely many exceptional values in a fixed bounded interval above this bound to avoid far ends coinciding with state edges on intervals of time.
The positive horizontal jumps for each weight sum in supremum to at most \(C_K r\), again by (3), since the support side is the same for all waves of a given solution and part.

Before applying (13), add the same constant \(A_0=C_K' r\) to both part weights, choosing \(A_0\ge\max_e|\sigma|\) by (3). This term will give strict control at compressions. The weights are still \(O_K(r)\), with unchanged spatial jumps.
At an \(i=k\) edge we show that summing (13) for the two parts with these weights contributes at most
\[
 -c Y_e+C_K\{r E_e+rX_e+h|\sigma|\} . \tag{16}\label{eq:16}
\]
Write the flux jump as for the transverse estimate and average the two expressions.
The term with the jump of \(d_i a\) is bounded above by \(C_K r E_e\).
For the weight jump term the sum of the two parts is \(\epsilon_e|\sigma|(B_k^++B_k^-)/2\).
If \(\alpha_k^-\) and \(\alpha_k^+\) have the same strict sign then use (11). For instance if \(\epsilon_e B_k^->0\), the principal term in (11) times \(\epsilon_e\alpha_k^-\) is nonpositive, so
\[
  \max(0,\epsilon_e B_k^-)\le C_K(r|\alpha_j^+|+h)|\alpha_k^-| .
\]
The other trace satisfies the reversed-side bound.
Write \(x=-|x|+2\max(x,0)\) and use boundedness of the coefficients to obtain (16).

If either trace of \(\alpha_k\) is zero or the two traces have opposite signs, set \(b^\pm=B_k^\pm\).
When either trace of \(\alpha_k\) is zero or \(d_k\) does not change sign, \(|b^-|+|b^+|=|[B_k]|\).
In this case both the weight jump term and \(Y_e\) are at most \(C_K r E_e\) in magnitude.
When \(d_k^-<0<d_k^+\), the strict expansion estimate after (10) gives \(|b^-|+|b^+|\le Ch|\sigma|\) for this sign case, again sufficient.
It remains to handle \(d_k^-\ge0\ge d_k^+\) with \(\alpha_k^-,\alpha_k^+\) of opposite signs.
Here (9) gives a shock, so \(\sigma<0\), and (12) with its derivative sign gives \({\rm sign}(\alpha_k^-)=\epsilon_e\).
Even without the constant \(A_0\), each part's entire contribution is nonpositive, with the incoming part on the left using the interval to the right and the incoming part on the right using the interval to the left.
Here the unweighted absolute density has relative flux jump \(-|b^-|-|b^+|\).
The added constant therefore contributes \(-A_0(|b^-|+|b^+|)\le-Y_e\). In all previous cases its contribution is bounded above by \(C_K r E_e\) by the one-sided estimate after (10). This proves (16).
At an opposite-family or auxiliary edge the contribution is at most \(C_K r E_e\).
Integrating (13) now gives
\[
 Y\le C_K\{ r D(0)+ rD_*+ r E + rX +h\}. \tag{17}\label{eq:17}
\]

\subsection{The total error}
By (14)--(15) with \(r\le1\), \(D_*+X\le C_K(D(0)+E)\).
Insert this in (17), use \(E=Y+rX+h\), and choose \(r\) so all terms \(C_K r E\) can be moved to the left.
Then
\[
 D_*+X\le C_K(D(0)+h),\qquad Y+rX+h\le C_K(rD(0)+h). \tag{18}\label{eq:18}
\]
In particular the sum of the absolute signed flux jumps (10) integrated over the whole slab is bounded by the second right hand side.
It matters here that the factor \(r\) multiplies the initial difference mass.
This is the quantity we can reduce by interpolation.

\section{Increments of the primitive and uniqueness}\label{sec:increments}
\subsection{Ordered backward curves}
For a scalar continuous \(g\) on an interval \(I\), define
\[
 J_n(g;I)=\sup_{x_1\le y_1\le\cdots\le x_n\le y_n,\ x_\ell,y_\ell\in I}
               \sum_{\ell=1}^n |g(y_\ell)-g(x_\ell)|,\qquad n\ge1.
\]
We omit \(I\) for the whole line.
For the \(i\)-th component of \(W\), we want to move the endpoints of such a list with the \(i\)-th secant speed so as to use (18).

Fix \(i\) and a finite ordered list of terminal points in the two superimposed approximations.
There are ordered Lipschitz polygonal paths from them backwards to time zero with speed \(\mu_i\) inside cells, and with the following boundary flux control.
On edges which they follow, \(|(\mu_i^\pm-s_e)\alpha_i^\pm|\le C_K h\) on both sides.
Here is a construction.
On each open time interval between successive vertex times of the overlay the edges are straight, disjoint and ordered.
Starting backwards at an interior point of an edge one can enter the left cell if \(d^-_i>0\), or the right cell if \(d^+_i<0\).
Whenever possible choose such a cell.
Otherwise \(d^-_i\le0\le d^+_i\) and one may follow the edge backwards.
Only a positive physical front of family \(i\) permits this, by (9) and separation, and there \(|d^\pm_i|\le Ch\) by the strength bound. A path reaches an edge from an interior cell backwards only if it can cross to the other side or must follow the edge under this rule.
Each crossed edge permits crossing only in one direction, so finitely many pieces suffice.
At a vertex time restart from the common endpoint.
Among incoming rays ordered from left to right at times just below the vertex, choose an exterior sector if the speed there enters it backwards.
If neither works, scan from left to right.
Either at some ray the left relative speed is nonpositive and the right one nonnegative, or an intervening cell's speed lies strictly between the slopes of its two bounding rays and its line enters that cell backwards.
This follows because the slopes decrease strictly from left to right for distinct rays ending at the same point and a cell entered backwards must have speed less than the left ray's slope and greater than the right one's. With no incoming ray use the single cell.
This includes degenerate equalities of a speed and a ray slope by the same weak sign test.
Finally sort all the paths pointwise, which preserves the rule on open pieces since it only switches paths where they agree. A path may touch another or coincide for a time.

Apply these paths to the \(2n\) endpoints in the definition of \(J_n\).
The integral of \(\alpha_i\) between any paired paths changes by the sum of interior signed flux jumps plus contributions of the two moving boundaries, as in (13) with the indicator weight and signed density.
In a cell the boundary terms vanish.
Edges followed contribute at most \(C_K h\) per endpoint per unit time.
Collapsed intervals have zero integral, and the integral is continuous across opening, closing or vertex times because densities are bounded and there are finitely many edges.
The interiors of the intervals are disjoint at every time.
Thus the sum of absolute changes for all pairs is at most \(C_K(rD(0)+h)+C_K n h\) by (18). Replacing \(\alpha_i\) at top and bottom by \(z_i\) costs at most \(C_K r(D(0)+D_*)\), once in total.
Taking suprema and using (4), then passing to limits for each fixed \(n\), gives the following estimate.

\begin{proposition}\label{prop:inc}
For the limits with data satisfying (1), for sufficiently small \(r\) depending on \(K,T\), every \(n\ge1\) and either component,
\[
 J_n(W_i(T))\le J_n(W_i(0))+C_K r\int_{\mathbb R}|u(0)-v(0)|\,dx . \tag{19}\label{eq:19}
\]
\end{proposition}

Indeed \(J_n\) changes by at most \(2n\) times a uniform error, and the initial \(D(0)\) is bounded by a fixed multiple of the initial \(L^1\) difference.
Generic translations may be taken with shift at most \(h\).
In (19) we need no uniformity in \(n\) of the vanished error \(nh\).
The coefficient of the first term is exactly one.

\subsection{An estimate independent of the time interval}
The coefficient \(C_K\) in (19) can grow with \(T\).
The initial distance may also be large compared to increments of the primitive, because of cancellation.
We separate the large excursions of the primitive from the remainder, for which we have (8).

For a scalar function set
\[
 Z_I(g)=\max\left\{\sup_I|g|,\ \sup_{n\ge1} n^{-1/2}J_n(g;I)\right\}.
\] For vectors take the maximum over components.
Constant extension of a function from a closed interval, using each endpoint on the corresponding side, preserves this quantity by clipping ordered endpoints.

\begin{proposition}\label{prop:uniform}
Consider two sets of compactly supported data satisfying (1), and let \(H=W(0)\) be any primitive of their difference.
The arbitrary constant on the left tail is retained by (4). For sufficiently small \(r\) depending on \(K,T\), their limits satisfy
\[
 Z_{\mathbb R}(W(T))\le 5 Z_{\mathbb R}(H). \tag{20}\label{eq:20}
\]
\end{proposition}
\begin{proof}
Write \(A=Z_{\mathbb R}(H)<\infty\).
If \(A=0\), (8) suffices.
Fix \(n\), and a constant \(B\ge1\) independent of \(n\) to be set later.
On the smallest closed interval enclosing the supports (or any bounded such interval), start at the left endpoint and stop successively the first time either component has changed by \(a_0=A/(B\sqrt n)\) from its value at the last stop.
Append the right endpoint if necessary and interpolate the original vector values linearly at these knots, extending constantly on the tails.
Call this interpolant \(H^c\).
For any \(m\) completed steps,
\(m a_0\le J_m(H_1)+J_m(H_2)\le2\sqrt m A\).
Thus at most \(4B^2 n\) complete steps occur, and
\[
 \|H-H^c\|_{\infty,\max}\le 2a_0,\qquad
 \int |(H^c)'| \le 10 B\sqrt n A .
\]
Each derivative value is the cell average of the initial state difference.
The intermediate datum \(v(0)+(H^c)'\) satisfies (1) with a constant \(K'\) depending only on \(K\) by the cell average bounds of Appendix~\ref{app:variation}, including at the two endpoints and on arbitrarily nonuniform cells.
In particular \(K'\) does not depend on \(n,B\) or \(a_0\).
Let \(u^c\) be its front tracking limit, unique by Lemma~\ref{lem:cone}. Give \(u^c-v\) the initial primitive \(H^c\), and \(u-u^c\) the initial primitive \(H-H^c\). This fixes the left constants in (4).
These primitives add at every time by (4). Use (19) for the former and (8) for the latter, with the same enlarged constants.
For each component,
\[
 J_n(W_i(T))\le \sqrt n A+4n a_0 + 10 C_{K'}rB\sqrt n A+4C_{K'} n a_0 .
\]
Here \(4n a_0\) covers interpolation of the initial increments.
Choose \(B\) with \(4(1+C_{K'})/B\le1\), then \(r\) so \(10 C_{K'}rB\le1\), after meeting the earlier requirements.
The result is at most \(3\sqrt n A\).
With \(n=1\), compare to the constant left tail of size at most \(A\), giving \(\sup |W_i(T)|\le4A\).
This implies (20) with room.
The argument also covers a nonzero constant primitive and zero state difference.
\end{proof}

\subsection{Joining intervals and changing scale}
\begin{lemma}\label{lem:join}
If an interval \(I\) is the union of \(m\ge1\) consecutive closed intervals each with \(Z\) at most \(A\), then \(Z_I\le 3\sqrt m A\).

\end{lemma}
\begin{proof}
Among the \(n\) test intervals let \(n_j\) count those contained in piece \(j\), assigning boundary ties only once.
The sum from these is at most \(A\sum\sqrt{n_j}\le A\sqrt{mn}\) by squaring and using the elementary sum of squares inequality.
Each remaining interval contains an interior partition point, hence there are at most \(\min(m,n)\) of them, each of cost at most \(2A\).
This proves the claim including the supremum part.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Return to the given solutions and the coordinate of Section~\ref{sec:coord}. For their transformed primitive difference define
\[
 Z(t)=\sup_{b\in\mathbb R} Z_{[b,b+t]}(W(t,\cdot)).
\]
It is at most \(Crt\) by the bounds in Section~\ref{sec:data} and the variation formula in Appendix~\ref{app:variation}, since the spatial derivative on an interval of length \(t\) is bounded by \(C r\).
Fix \(Q>1\).
For each \(t>0\) and spatial origin \(x_0\), use the rescaled variables and potential difference
\[
 \tau=\frac{t'-t}{t},\qquad \xi=\frac{x-x_0}{t},\qquad
 \widehat W(\tau,\xi)=\frac{1}{t}W\big(t(1+\tau),x_0+t\xi\big).
\]
In particular elapsed time zero now refers to the positive time \(t\).
The state and flux derivatives retain their normalization, and the equation and entropy inequalities are unchanged after multiplication by positive factors.
On the rescaled slab \(0\le\tau\le T=Q-1\), the state bounds for all intervals are \(C r,C(r+|I|)\).
For a terminal interval of rescaled length \(Q\), take a base interval extended by \(\Lambda T+1\) on either side.
Cut both initial states to zero outside it.
They satisfy (1) with \(K\) determined by \(Q\) and the fixed bounds.
Use the constant extension of the initial primitive difference.
On the terminal interval Lemma~\ref{lem:cone} identifies the evolved primitive difference with the given one, since the base normalization matches and the whole terminal interval is strictly inside the cone.
Use Lemma~\ref{lem:cone} with the enlarged constants for the approximations in (3). The base is covered by at most \(m=\lceil Q+2\Lambda(Q-1)+2\rceil\) adjacent intervals of length at most one.
By Lemma~\ref{lem:join} and (20), multiplying the primitive back by \(t\), we get
\[
 Z(Qt)\le 15\sqrt m Z(t). \tag{21}\label{eq:21}
\]
Every smallness requirement so far depends on the prescribed \(Q\), the original fixed bounds and the flux, independently of \(t\), location and initial datum.

Take \(Q\) so large that \(15\sqrt m/Q<1\).
Such a \(Q\) exists since \(\Lambda\) was fixed before \(Q\).
Now take \(\delta>0\) small enough for all the state neighborhoods and requirements on \(r=\sqrt a\) for this fixed \(Q\), including those needed for the intermediate data.
For every fixed \(t>0\), applying (21) \(k\) times yields \(Z(t)\le Cr t(15\sqrt m/Q)^k\).
Letting \(k\) tend to infinity forces \(Z(t)=0\).
Hence \(W=0\) on all positive slices.
The identity \(x=y-cV(t,y)\) gives the same inverse for the two solutions.
Their original primitives thus agree, and spatial differentiation followed by the inverse linear change gives equality of the original two solutions almost everywhere, for the zero as well as the positive amplitude case.
The only use of the initial trace was to supply a common initial primitive.
Neither individual trace needs a quantitative rate.
\end{proof}

\appendix
\section{Local analysis and traces}\label{app}
\subsection{Local inversion}
We recall the local inversion argument to specify the uniformity in our uses of wave curves.
For an equation \(G(x,y)=0\) of class \(C^k\), \(k\ge1\), near a zero with invertible square \(G_y\), the corresponding branch \(y(x)\) is \(C^k\).
Indeed the map \(y\mapsto y-G_y(x_0,y_0)^{-1}G(x,y)\) has derivative norm at most \(1/2\) on a small closed ball and sends it to itself after reducing the parameter neighborhood.
Iteration converges uniformly by summing geometric differences, gives the unique fixed point there and gives Lipschitz dependence by subtracting the two fixed point equations.
The first-order expansion yields \(y'=-G_y^{-1}G_x\), then differentiation gives the claimed regularity.
The same argument applies to inverse maps.
The product and chain rules follow by multiplying or composing first-order expansions.
For the integral of a continuous derivative along a segment, telescope over subdivisions and apply the scalar mean value theorem.
The latter follows by taking extrema after subtracting the secant, using nested bisection on a compact interval.
Iterating the segment identity gives Taylor bounds through the orders used in the paper, with uniform remainders on compact subsets by uniform continuity.

\subsection{Smoothing and representatives}\label{app:smooth}
We use dominated convergence, Tonelli's and Fubini's theorems, density of interval steps in \(L^1(\mathbb R)\), Lebesgue differentiation and completeness of \(L^1\) in the forms in \cite[3.31, 5.28, 5.32, 3.47, 4.10, 7.24]{Ax}. In particular the differentiation statement concerns the average absolute deviation from the value at the center.
When integrating locally all variables may be restricted to bounded intervals or slightly larger rectangles.
Use Borel versions modulo null sets (Lebesgue measure is the completion, and representatives follow by replacing countably many level sets). Our changes in a single space coordinate and their inverses preserve null sets by slice-wise Lipschitz bounds and Tonelli's theorem.
Products with counting measure in sums are \(\sigma\)-finite.
Bounded integrands and compactly supported convolutions on finite boxes allow Fubini's theorem.
Uniform bounds there suffice for dominated convergence.
Section-wise arguments on larger domains use a countable exhaustion.

Translation tends to the identity in local \(L^1\) for bounded functions.
In one dimension truncate to a larger interval and use density of interval steps and the symmetric difference of translated intervals.
In two dimensions shift one coordinate at a time and use dominated convergence and Fubini's theorem on slices.
Hence averages against nonnegative smooth kernels of mass one with support shrinking to the origin converge in local \(L^1\), by the triangle inequality and Fubini's theorem.
Convolution commutes with distributional derivatives in the interior by testing the derivative on translates of the reflected kernel.
From \(L^1\) convergence we may take an a.e. converging subsequence by making the sum of \(L^1\) errors finite and applying Tonelli's theorem.
Completeness gives limits for \(L^1\)-Cauchy sequences, componentwise.
Lebesgue differentiation gives the a.e. derivative of an indefinite integral on an interval after extension by zero, since one-sided mean errors are at most twice symmetric ones.
Indefinite integration gives the distributional primitive by Fubini's theorem. A function with zero distributional derivative on an interval is constant a.e. by convolution and \(L^1\) convergence.
Likewise, vanishing of a partial derivative gives constancy on almost all corresponding slices, by the same argument on rectangles.

\subsection{Variation and cell averages}\label{app:variation}
Take total variation of a vector on an open interval to be the supremum of sums of distances at ordered points of a full-measure set of Lebesgue points.
Finite sums at other Lebesgue points are obtained by approximation by such points, by Lebesgue differentiation.
If this bound is finite, left and right limits exist throughout the interval and at finite endpoints.
Otherwise successive separated pairs approaching a point give infinite variation.
Taking the right limits preserves the bound and the function a.e., since jumps larger than each positive threshold are finite on bounded intervals of finite variation.
This convention also proves lower semicontinuity under \(L^1\) convergence by taking a subsequence and passing in finite sums.
Averages of translates have variation at most the averaged bound on a slightly enlarged interval by the triangle inequality.
For a smooth function variation equals the integral of derivative norm, by Riemann sums.
For an indefinite integral of an \(L^1\) function the same assertion follows by density of interval steps, since the variation of the difference is bounded by the \(L^1\) difference of the integrands.

Cell averaging on disjoint consecutive intervals bounds the variation of the list of averages by the original variation on their union.
Average an ordered choice of one sample per interval, using Fubini's theorem.
On a subinterval \(I\) intersecting long boundary cells one may discard each of the at most two partially included cells at cost at most four times the original supremum norm in total.
Hence a bound \(K(r+|I|)\) for all \(I\), with amplitude \(Kr\), persists up to a fixed factor for arbitrary partitions.
Cutting off by zero adds at most \(2Kr\). A function supported on a fixed interval with bounded total variation and amplitude can be approximated in \(L^1\) with error at most mesh times total variation by uniform cell averages (bound each oscillation by the cell variation). Such families are precompact by successive subsequences on the finitely many cell values for a sequence of meshes tending to zero, and completeness of \(L^1\).
The bounded finite-dimensional subsequence property follows by nested cubes.
Equi-Lipschitz time trajectories of this type admit subsequences converging uniformly in time in \(L^1\) by extraction on a countable dense set followed by the common time modulus.

\subsection{Positive times and traces on sloping lines}\label{app:traces}
If a bounded weak solution \(u\) has spatial variation bounded on a fixed enlargement of an interval by \(V\) on a time slab, then it has an \(L^1\)-continuous version there with temporal Lipschitz constant at most \(\operatorname{Lip}(f)V\) on the interior interval.
Smooth in both variables on smaller rectangles.
The equation gives \((u_h)_t=-(f(u)_h)_x\) and variation of the latter flux is bounded by \(\operatorname{Lip}(f)V\) by the averaging property above.
Integrate in time, pass to an a.e. set of times with \(L^1_x\) convergence by the preceding subsequence argument and Fubini's theorem, and extend by continuity.
Lower semicontinuity retains amplitude and variation bounds by shrinking enlargements.
At a specified strong trace the extension takes that value.
The construction is consistent on overlapping rectangles by equality a.e.

For fixed slope \(p\) and a strip \(x=b+pt\) with \(b\) in a bounded interval \(J\) and time in \((s,s+h)\), let \(V\) bound spatial variation on a slight enlargement of the swept interval.
Then
\[
 \int_J \operatorname{TV}_{t\in(s,s+h)} u(t,b+pt)\,db
 \le (|p|+\operatorname{Lip}(f)) h V .
\]
For the smoothed function integrate the norms of the two partial derivatives as above.
Translations on each slice and Fubini's theorem give \(L^1\) convergence in the new coordinates.
Pass along a subsequence with \(L^1_t\) convergence a.e. in \(b\).
Lower semicontinuity of variation and integration yield the inequality (for a bounded truncation use the increasing infima of the tails and dominated convergence, then the definition of the nonnegative integral). Variation as a function of the slice is measurable by taking variations of increasingly fine cell averages, which converge in \(L^1\) by density of interval steps.
For a.e. \(b\) this value trace coincides a.e. in time with both one-sided spatial traces, by the countable jump property and Fubini's theorem.
Ignore end times or exhaust by smaller slabs.
In particular the weak equation or entropy inequality on a region between such lines includes the usual signed boundary flux \(q-p\eta\) (or \(f-pu\)) when tested up to a side.
Indeed insert an interior linear cutoff of width \(\zeta\) along the side, obtained also by smooth approximation, and use dominated convergence on the one-sided averages as \(\zeta\downarrow0\).
The sign is given by the derivative of the cutoff and reverses on the adjoining region.

\paragraph{AI assistance.}
An AI assistant developed the proof, drafted the manuscript and checked the mathematical arguments.

\end{document}